\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\MRC}{\mathrm{MRC}_R}

\newcommand{\Ks}{K^{*}}

\title{Smoothness of Maximal Robust Commitment\\for Non-Clairvoyant Scheduling with a Predicted Order}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In non-clairvoyant single-machine scheduling with a predicted order of the jobs, the algorithm Maximal Robust Commitment $\MRC$ of \cite{BP26} attains the best possible trade-off between consistency $c(R)$ and robustness $R$ among deterministic algorithms. Whether its cost degrades gracefully with the prediction error was left open in \cite{BP26}. We measure the error by the inversion error $\eta=\sum(p_i-p_k)$ over the pairs predicted in the wrong order. We prove that for every $R>2$ and every instance,
\[
\mathrm{cost}(\MRC)\;\le\;c(R)\,\OPT+2\Ks\,\eta,\qquad \Ks=\frac{R-c(R)}{R-2},
\]
and $\mathrm{cost}(\MRC)\le c(R)\,\OPT+(2\Ks-1)\,\eta$ whenever $\eta\le (R-2)\OPT/2$. The multiple of $\eta$ does not depend on the number of jobs. We also show that no multiple smaller than $\Ks$ is possible for $\MRC$: an explicit family of instances approaches $c(R)\,\OPT+\Ks\,\eta$ from below. The best multiple therefore lies in $[\Ks,2\Ks]$. The proof extends the layer-by-layer cost accounting of \cite{BP26} to an arbitrary predicted order, where the extra cost is paid by the inversions, and re-runs the comparison argument of \cite{BP26} against a target profile with a margin of size $\eta/\OPT$. Whether the multiple $\Ks$ itself is attained remains open.
\end{abstract}

\section{Introduction}

In non-clairvoyant scheduling, $n$ jobs with unknown processing times $p_1,\dots,p_n$ are available at time $0$ on one machine, preemption is allowed, and the goal is to minimize the sum of the completion times. The processing time of a job becomes known only when it completes. The optimum $\OPT$ schedules the jobs in order of increasing size. In the learning-augmented setting the algorithm also receives a prediction, here an order of the jobs, which may be wrong. An algorithm is $c$-consistent if it is $c$-competitive when the predicted order is correct, and $R$-robust if it is $R$-competitive for every predicted order.

The exact trade-off between consistency and robustness for deterministic algorithms was determined in \cite{BP26}: for every $R>2$ the algorithm Maximal Robust Commitment $\MRC$ is $R$-robust and $c(R)$-consistent with
\[
c(R)=R\Bigl(1-\bigl(1-\tfrac{R+2}{R^{2}}\bigr)^{\frac{R}{R+2}}\Bigr),
\]
and no deterministic $R$-robust algorithm has smaller consistency. Consistency and robustness describe the two extremes of a correct and an arbitrary prediction. In between, one asks that the cost degrade gracefully with the prediction error, for instance as $c(R)\,\OPT$ plus a multiple of the inversion error
\[
\eta=\sum_{i<k,\;p_i>p_k}(p_i-p_k),
\]
the sum over the pairs that the prediction places in the wrong order \cite{LM22}. This is the smoothness criterion. It asks for a multiple $K$ that does not depend on $n$. The question whether $\MRC$ satisfies it was stated as open in \cite{BP26}.

\paragraph{Contributions.} Write $\Ks=(R-c(R))/(R-2)$. For $R=3$ we have $\Ks\approx1.844$, for $R=2.2$ we have $\Ks\approx 3.81$.

\begin{table}[h]
\centering
\small\begin{tabular}{@{}p{3.2cm}p{8.2cm}l@{}}
\toprule
 & Multiple $K$ in $\mathrm{cost}\le c(R)\OPT+K\eta$ & Source\\
\midrule
Previous best bound & none known (stated as open in \cite{BP26}) & \\
Upper bound & $K=2\Ks$ for all $\eta$; $K=2\Ks-1$ if $\eta\le(R-2)\OPT/2$ & Theorem~\ref{thm:upper}\\
Lower bound & no $K<\Ks$ works for all $n$ & Theorem~\ref{thm:lower}\\
\bottomrule
\end{tabular}
\end{table}

\begin{itemize}
\item \textbf{Smoothness (Theorem~\ref{thm:upper}).} For every $R>2$ and every instance, $\mathrm{cost}(\MRC)\le c(R)\OPT+2\Ks\eta$. The multiple is independent of $n$, so $\MRC$ satisfies the smoothness criterion.
\item \textbf{A lower bound on the multiple (Theorem~\ref{thm:lower}).} A family with one long job and many unit jobs, predicted in the worst order, gives $(\mathrm{cost}-c(R)\OPT)/\eta\to\Ks$ from below. Hence the best multiple lies in $[\Ks,2\Ks]$.
\item \textbf{Method.} The cost of $\MRC$ is charged to layers of the elapsed-time axis in \cite{BP26}. We show that the same accounting holds for an arbitrary predicted order, up to a pair term that is bounded by the inversions (Section~\ref{sec:layer}). The first-violation argument of \cite{BP26} is then repeated against a target profile that vanishes on an initial interval whose length is proportional to $\eta/\OPT$ and is a rescaled copy of the profile of \cite{BP26} afterwards (Sections~\ref{sec:target} and~\ref{sec:budget}).
\end{itemize}

\paragraph{Scope.} The statements of \cite{BP26} that are used are listed in Section~\ref{sec:prelim} and are taken as stated there. The results here are proved on paper. The numerical checks of Section~\ref{sec:numerics} are exact rational simulations on finite families and do not replace the proofs. The question whether the multiple $\Ks$ suffices is not decided here (Section~\ref{sec:open}). The algebra of the family of Theorem~\ref{thm:lower} (the identity, the exact ratio at $L_0$ and the violation of every multiple below $\Ks$ for some $n$) is machine-checked in Lean and Mathlib; the files are in the folder \texttt{laif/nonclairvoyant-smoothness/lean} of the repository \texttt{ssenge/LAIF}. The closed form of the cost on the family and Theorem~\ref{thm:upper} are not formalized.

\section{Setting and facts from \texorpdfstring{\cite{BP26}}{[1]}}\label{sec:prelim}

\paragraph{Instance and algorithm.} There are $n$ jobs with sizes $p_1,\dots,p_n>0$. The jobs are indexed so that the predicted order $\sigma$ is the identity; the sizes are arbitrary. At time $t$ job $i$ has elapsed time $e_i(t)$ and is complete when $e_i=p_i$. Let $N(t)$ be the number of unfinished jobs and $F(t)=\int_0^tN$ the cost paid so far. The final value $F(\infty)$ is the total completion time of the run, written $\mathrm{cost}$. The optimum is $\OPT=\sum_i(n-i+1)\,p_{(i)}$ with the sizes sorted increasingly. For $s\ge0$ put $n_s=\#\{i:p_i>s\}$ and $\Phi_s(p)=n_s(n_s+1)/2$; then $\OPT=\int_0^\infty\Phi_s(p)\,ds$, and
\[
w(s)=\frac1{\OPT}\int_0^s\Phi_v(p)\,dv
\]
is continuous and nondecreasing from $0$ to $1$ on $[0,p_{\max}]$. For every bounded Borel function $g$ and every $\ell\ge0$,
\begin{equation}\label{eq:cov}
\int_0^\ell\Phi_s(p)\,g(w(s))\,ds=\OPT\int_0^{w(\ell)}g(v)\,dv,\qquad \int_\ell^\infty\Phi_s(p)\,ds=(1-w(\ell))\,\OPT .
\end{equation}

For a state $e=e(t)$ define $\Phi(e)=\sum_ie_i+\sum_{i<k}\min(e_i,e_k)$ and the slack $D=F-R\,\Phi(e)$. The job $j$ with the smallest index among the unfinished jobs is \emph{committed}; the other unfinished jobs \emph{wait}. The algorithm $\MRC$ (Algorithm~1 of \cite{BP26}) keeps $D\le0$ at all times. While $N\ge2$ it either runs $j$ alone (commit branch) or, when $D=0$ and committing would raise $D$, runs $j$ at the largest rate $a<1$ that keeps $D=0$ and shares the remaining rate equally among the waiting jobs (mixing branch). It is $R$-robust and, for a correct order, $c(R)$-consistent.

\paragraph{Facts from \cite{BP26}.} The following statements are proved in Appendices A to D of \cite{BP26} for an arbitrary predicted order, unless noted. Put $\ell(t)$ for the common elapsed time of the waiting jobs (the \emph{level}), kept at its last value once fewer than two jobs are unfinished.

\begin{itemize}
\item[(F1)] (Lemma A.1) $\Phi(e)=\int_0^\infty\Phi_s(e)\,ds$ with $\Phi_s(e)=k_s(k_s+1)/2$ and $k_s=k_s(e)=\#\{i:e_i>s\}$.
\item[(F2)] (Lemmas B.1 and B.3) The waiting jobs have a common elapsed time $\ell$, and $e_j\ge\ell$. The level $\ell(t)$ is continuous, nondecreasing, starts at $0$ and is constant while $j$ runs alone. The run has $O(n^2)$ events, and between events $N$, $\gamma_c=1+\#\{i:e_i>e_j\}$ and $\gamma_r=1+\#\{i\ne j:e_i>\ell\}+N/2$ are constant. In the commit branch $D'=N-R\gamma_c$ and in the mixing branch $D'=0$.
\item[(F3)] (Lemma B.2) The right derivative of $\Phi$ along a state in which $j$ runs at rate $a$ and the waiting jobs share rate $1-a$ equally is $a\gamma_c+(1-a)\gamma_r$.
\item[(F4)] (Theorem C.1) $D(t)\le0$ for all $t$; hence $\mathrm{cost}\le R\,\OPT$.
\item[(F5)] (first part of Lemma D.2) For all $t$, $F(t)=\int_0^\infty F_s\,ds$ with $F_s=\sum_{i:\,e_i(t)>s}N(\tau_i(s))$, where $\tau_i(s)$ is the time at which $e_i$ crosses $s$. The proof uses only that the run never idles and that the rates are piecewise constant, so the statement also holds for a continuation in which a single unfinished job is run alone.
\item[(F6)] (Lemma D.5) Let $q(\xi)=\tfrac12\bigl((1-\xi)^2-(R-1)\bigr)$, $h(\xi)=\xi-\tfrac{1+R}{2}\xi^2$, $\tilde\xi=1/(1+R)$ (so $h$ is increasing on $[0,\tilde\xi]$), and for a nondecreasing $x:[0,1]\to[0,1]$ put $\Gamma_x(w)=\int_0^wq(x(v))\,dv+(1-w)\,h(x(w))$. There are $\tilde w^*\in(0,1)$ and a nondecreasing profile $x^*$ with $x^*<\tilde\xi$ on $[0,\tilde w^*)$ and $x^*=1$ on $[\tilde w^*,1]$ such that $\Gamma_{x^*}=0$ on $[0,\tilde w^*)$, $\int_0^{\tilde w^*}q(x^*)+(1-\tilde w^*)h(\tilde\xi)=0$, and $\int_0^1(1-x^*)^2\,dw=c(R)-1$.
\end{itemize}

A layer $s$ is \emph{regular} if it is not a job size and not a value taken by the level on an interval of constancy. All layerwise statements below are for regular layers, that is, for all but finitely many $s$, which is all that the integrals need. Write $U_s=N(t_s)$ with $t_s$ the first time the level equals $s$, and $U_s=0$ if the level never reaches $s$.

\section{A lower bound on the multiple}\label{sec:lower}

\begin{theorem}\label{thm:lower}
Let $R>2$ and $n>R$. Put $T=\dfrac{R\,n(n-1)}{2(n-R)}$ and $L_0=T-(n-1)$. On the instance $p=(L,1,\dots,1)$ with $n-1$ unit jobs and $L>L_0$, predicted in the order $1,\dots,n$,
\[
\mathrm{cost}(\MRC)=(n-1)\,T+L+n-1,\qquad \OPT=\tfrac{n(n-1)}2+(n-1)+L,\qquad \eta=(n-1)(L-1).
\]
For $L=\lambda n$ with $\lambda>(R-2)/2$ fixed,
\[
\frac{\mathrm{cost}-c(R)\,\OPT}{\eta}\;\longrightarrow\;\frac{R-c(R)}{2\lambda}\qquad(n\to\infty).
\]
Hence $\sup\,(\mathrm{cost}-c(R)\OPT)/\eta\ge\Ks$, and no multiple $K<\Ks$ that is independent of $n$ satisfies $\mathrm{cost}\le c(R)\OPT+K\eta$ on all instances.
\end{theorem}

\begin{proof}
Since $R(n-1)>2(n-R)$ for $R>2$, we have $T=(n-1)\cdot\frac{Rn}{2(n-R)}>n$, so $L_0>1$ and $\eta>0$ for $L>L_0$. At time $0$ we have $N=n$, all elapsed times are $0$, $D=0$, and the committed job is job $1$. Then $\gamma_c=1<N/R$, so the mixing branch applies, with $\gamma_r=1+N/2$ because no job is above the level. Job $1$ runs at rate
\[
a=\frac{\gamma_r-N/R}{\gamma_r-\gamma_c}=1-\frac{2(n-R)}{R\,n}\in(0,1),
\]
and each waiting job runs at rate $w=(1-a)/(n-1)=\frac{2(n-R)}{R\,n(n-1)}=1/T$. While no job completes, $N$, $\gamma_c$, $\gamma_r$ and the rates are constant and $D$ stays $0$. The first event is the level reaching $1$ at time $T=1/w$: job $1$ would complete only at time $L/a$, and $aT=T-(n-1)=L_0<L$. At time $T$ the $n-1$ unit jobs complete together and contribute $(n-1)T$. Afterwards $N=1$, job $1$ runs alone, and since the machine does not idle, job $1$ completes at $L+n-1$. This gives the cost. The values of $\OPT$ and $\eta$ follow because every pair $(1,k)$ is inverted with difference $L-1$.

For $L=\lambda n$ we have $T=\frac R2n+O(1)$, so $(n-1)T=\frac R2n^2+O(n)$, $\OPT=\frac{n^2}2+O(n)$ and $\eta=\lambda n^2+O(n)$. Hence $\mathrm{cost}-c\,\OPT=\frac{R-c}2n^2+O(n)$, and the quotient with $\eta$ tends to $(R-c)/(2\lambda)$. The condition $L>L_0$ reads $\lambda>(R-2)/2+o(1)$. Letting $\lambda\downarrow(R-2)/2$ gives the supremum $(R-c)/(R-2)=\Ks$. \qedhere
\end{proof}

\begin{remark}
On this family and for $L\ge L_0$ the bound with the multiple $\Ks$ holds exactly: using $R-c=\Ks(R-2)$ and the invariant $D(T)=0$, that is $nT=R\bigl(T+n(n-1)/2\bigr)$, one finds $\mathrm{cost}-c\OPT-\Ks\eta=-\Ks T-(\Ks(n-1)+c-1)(L-L_0)<0$. For $L=L_0$ the run reaches the robustness bound $R\,\OPT$, with $\eta\to(R-2)\OPT$.
\end{remark}

Values of $\Ks$: $R=2.2$: $3.81$; $R=3$: $1.844$; $R=5$: $1.318$; $R=10$: $1.124$.

\section{Layer accounting for an arbitrary order}\label{sec:layer}

Fix a state of the run at time $t$, or a state obtained from such a state by letting the committed job run alone for a while (a \emph{commit continuation}). Let $\ell=\ell(t)$ and $k_s=k_s(e(t))$. For regular $s$ call a job with $e_i(t)>s$ a \emph{crosser} of $s$, and define the pair term
\[
C_s=C_s(t)=\#\bigl\{(a,b):\ e_a(t)>s,\ p_b\le s,\ b\text{ unfinished at time }\tau_a(s)\bigr\}.
\]
For a correct order, no such pair exists, because a committed job is then the smallest unfinished job, and this is why $C_s$ does not appear in \cite{BP26}.

\begin{lemma}[layer accounting]\label{lem:layer}
For regular $s<\ell$,
\[
F_s=\Phi_s(p)+\frac{U_s(U_s-1)}2+C_s,
\]
and for regular $s>\ell$,
\[
F_s=k_s\,n_s-\frac{k_s(k_s-1)}2+C_s,\qquad \Phi_s(e)=\frac{k_s(k_s+1)}2.
\]
\end{lemma}

\begin{proof}
By (F5), $F_s=\sum_{i\text{ crosser}}N(\tau_i(s))$. At time $\tau_i(s)$ split the unfinished jobs into those with $p>s$ and those with $p\le s$. Summed over crossers $i$, the second group is $C_s$. In the first group, count each crosser $i$ itself (this gives $k_s$ in total); each unordered pair $\{i,i'\}$ of crossers, once for each of $i,i'$ that is unfinished when the other crosses, that is, once or twice (at least once, because the later crosser has not yet crossed when the earlier one does, so it is unfinished then); and each pair of a crosser and a non-crosser with $p>s$ exactly once (the non-crosser has $e\le s<p$, so it is unfinished). With $W_s$ the number of crosser pairs counted twice,
\[
F_s=k_s+\binom{k_s}{2}+W_s+k_s(n_s-k_s)+C_s=k_s\,n_s-\frac{k_s(k_s-1)}2+W_s+C_s .
\]
It remains to compute $W_s$. A job that crosses $s$ at a time $\tau$ with $\ell(\tau)<s$ is the committed job: the waiting jobs have elapsed time $\ell(\tau)<s$, and every other job is complete. At that moment all other unfinished jobs are waiting below $s$, so none of them has crossed $s$. Jobs can also cross $s$ at the time $t_s$ at which the level reaches $s$; at that time all waiting jobs and possibly $j$ are at or above $s$ and all unfinished jobs have $p>s$.

If $s>\ell$, every crossing happened while the level was below $s$, one crosser at a time, so an earlier crosser is complete when a later one crosses. Hence $W_s=0$, which gives the second formula; $\Phi_s(e)$ is (F1).

If $s<\ell$, every job with $p>s$ has crossed $s$, so $k_s=n_s$. A crosser pair is counted twice exactly when both jobs are unfinished when the other crosses; by the previous paragraph this happens exactly for the pairs among the $U_s$ jobs that are unfinished at $t_s$ (all of which have $p>s$ and have crossed $s$ by $t_s$). So $W_s=\binom{U_s}2$, and $k_s n_s-\binom{k_s}2+\binom{U_s}{2}$ with $k_s=n_s$ equals $\Phi_s(p)+\binom{U_s}2$. \qedhere
\end{proof}

\begin{lemma}[pairs are paid by inversions]\label{lem:pairs}
For every regular $s$ and every state as above, $C_s\le\eta_s:=\#\{(a,b):\ a<b,\ p_b\le s<p_a\}$, and $\int_0^\infty\eta_s\,ds=\eta$.
\end{lemma}

\begin{proof}
Let $(a,b)$ be counted in $C_s$: $a$ crosses $s$ at time $\tau$, $p_a>s\ge p_b$, and $b$ is unfinished at $\tau$. If $\ell(\tau)=s$, every unfinished job has $p>s$, which contradicts $p_b\le s$. So $\ell(\tau)<s$, and $a$ is the committed job, that is, the first unfinished job in $\sigma$; since $b$ is unfinished, $a<b$. So $(a,b)$ is an inverted pair with $s\in[p_b,p_a)$. A pair is counted at most once per layer. Finally $\int\eta_s\,ds=\sum_{a<b,\,p_a>p_b}(p_a-p_b)=\eta$. \qedhere
\end{proof}

\begin{corollary}[cost identity]\label{cor:cost}
\[
\mathrm{cost}(\MRC)=\OPT+S+\int_0^\infty C_s\,ds,\qquad S=\int_0^\infty\frac{U_s(U_s-1)}2\,ds,\qquad 0\le\int_0^\infty C_s\,ds\le\eta,
\]
where $C_s$ refers to the final state.
\end{corollary}

\begin{proof}
In the final state all jobs are complete, $e=p$, and the level has its final value $\ell_f$. For $s>\ell_f$ we have $k_s=n_s$ and $U_s=0$, so Lemma~\ref{lem:layer} gives $F_s=\Phi_s(p)+C_s$. For $s<\ell_f$ use the first formula. Integrate over $s$ and use (F5) and $\OPT=\int\Phi_s(p)\,ds$. The bound on $\int C_s$ is Lemma~\ref{lem:pairs}. \qedhere
\end{proof}

\section{A target profile with a margin}\label{sec:target}

Let $\beta\ge0$ and $w_0=2\beta/(R-2)<1$. With $x^*$ and $\tilde w^*$ from (F6) define
\[
x(w)=\begin{cases}0,& 0\le w<w_0,\\ x^*\!\Bigl(\dfrac{w-w_0}{1-w_0}\Bigr),& w_0\le w<\tilde w:=w_0+(1-w_0)\tilde w^*,\\ 1,& \tilde w\le w\le1.\end{cases}
\]
It is nondecreasing, right-continuous, $x<\tilde\xi$ before $\tilde w$ and $x=1$ afterwards.

\begin{proposition}\label{prop:target}
(i) $\Gamma_x(w)=-\beta$ for $w_0\le w<\tilde w$. (ii) $\int_0^{\tilde w}q(x)\,dv+(1-\tilde w)\,h(\tilde\xi)=-\beta$. (iii) $\int_0^1(1-x)^2\,dw=(c-1)+2(\Ks-1)\,\beta$.
\end{proposition}

\begin{proof}
Since $q(0)=(2-R)/2$, we have $\int_0^{w_0}q(0)=-(R-2)w_0/2=-\beta$. For $w\ge w_0$ substitute $u=(w-w_0)/(1-w_0)$, so that $\int_{w_0}^wq(x)=(1-w_0)\int_0^uq(x^*)$ and $1-w=(1-w_0)(1-u)$. Then $\Gamma_x(w)=-\beta+(1-w_0)\,\Gamma_{x^*}(u)=-\beta$ by (F6), which is (i). The same computation at $w=\tilde w$ gives (ii) by the second identity of (F6). For (iii),
\[
\int_0^1(1-x)^2=w_0+(1-w_0)(c-1)=(c-1)+(2-c)\,w_0,
\]
and $(2-c)\,w_0=2\beta\,(2-c)/(R-2)=2(\Ks-1)\beta$ because $\Ks-1=(2-c)/(R-2)$. \qedhere
\end{proof}

The profile is self-similar: the differential equation that characterizes $x^*$ is invariant under $1-w\mapsto(1-w_0)(1-w)$, which is why the margin problem on $[w_0,1]$ reproduces the margin-free problem and why the constant $\Ks=(R-c)/(R-2)$ appears.

\section{The budget inequality}\label{sec:budget}

\begin{theorem}\label{thm:budget}
Let $\beta=\eta/\OPT$, assume $w_0=2\beta/(R-2)<1$, let $x$ be the profile of Section~\ref{sec:target}, and put $T_s=\Phi_s(p)\,(1-x(w(s)))^2$. Then for every regular $s$
\[
\frac{U_s(U_s-1)}2\le T_s,\qquad\text{hence}\qquad S\le\OPT\int_0^1(1-x)^2\,dw=\OPT\bigl[(c-1)+2(\Ks-1)\beta\bigr].
\]
\end{theorem}

\begin{proof}
The proof follows the first-violation argument of Theorem D.4 of \cite{BP26}. Suppose the claim fails. Let $\mathcal T$ be the set of times $t$ in the mixing branch with $N(t)\ge2$ and $N(N-1)/2\ge T_{\ell(t)}$. As in \cite{BP26}, using only (F2) and the right-continuity of $T_s$ in $s$, if $\mathcal T=\emptyset$ then the inequality holds for all regular $s$, and otherwise $\mathcal T$ has a least element $t^*$. We show that $\mathcal T=\emptyset$. Suppose $t^*$ exists, and write $u=N(t^*)$, $\ell=\ell(t^*)$, $z=e_j(t^*)\in[\ell,p_j)$.

\emph{(a) No violation while $x=0$.} Every unfinished job has $p>\ell$ (a waiting job has $p>e=\ell$; for $j$, $p_j>e_j\ge\ell$), so $u\le n_\ell$ and $u(u-1)/2<n_\ell(n_\ell+1)/2=\Phi_\ell(p)$. Hence $t^*\in\mathcal T$ forces $x(w(\ell))>0$, that is, $w(\ell)\ge w_0$.

\emph{(b) The state at $t^*$.} By minimality of $t^*$, the layers below $\ell$ are within budget, $U_s(U_s-1)/2<T_s$ for regular $s<\ell$. At $t^*$ the budget is exceeded, $u(u-1)/2\ge T_\ell$. Moreover $D(t^*)=0$ and $\gamma_c<u/R$, by (F2) and (F4).

\emph{(c) A hypothetical commit.} For $z'\in[z,p_j]$ let $e'$ be $e(t^*)$ with $e'_j=z'$ and put
\[
\psi(z')=F(t^*)+u\,(z'-z)-R\,\Phi(e').
\]
This is the slack after letting $j$ run alone from $z$ to $z'$ (with the other jobs frozen). Then $\psi(z)=0$ and, by (F3) with $a=1$, $\psi'(z+)=u-R\gamma_c>0$. So $\psi(z')>0$ for some $z'$, and we show that $\psi(z')\le0$ for all $z'$, a contradiction.

The commit changes only the layers in $[z,z')$, in which $k_s$ increases by one and $F_s$ by $u$ (F5). The state after the commit is a commit continuation, so Lemma~\ref{lem:layer} applies to it, with its own pair term $C'_s$. With $k=k'_s$ the number of crossers after the commit, and by (F1) and Lemma~\ref{lem:layer},
\begin{equation}\label{eq:psi}
\psi(z')=\int_0^\ell\Bigl[\tfrac{U_s(U_s-1)}2+C_s-(R-1)\Phi_s(p)\Bigr]ds+\int_\ell^\infty\Bigl[k\,n_s-\tfrac{k(k-1)}2-R\tfrac{k(k+1)}2+C'_s\Bigr]ds.
\end{equation}

\emph{(d) Layers below $\ell$.} By (b), $\tfrac{U_s(U_s-1)}2-(R-1)\Phi_s(p)\le T_s-(R-1)\Phi_s(p)=2\,\Phi_s(p)\,q(x(w(s)))$. With \eqref{eq:cov} the first integral is at most
\[
2\,\OPT\int_0^{w(\ell)}q(x(v))\,dv+\int_0^\ell C_s\,ds .
\]

\emph{(e) Layers above $\ell$.} Fix $s\ge\ell$ and write $m=n_s$, $k=k'_s$, and let $u^{\le}$ be the number of unfinished jobs at $t^*$ with $p\le s$. They have $p>\ell$, so $d:=n_\ell-m\ge u^{\le}$. A crosser of $s$ after the commit is a complete job with $p>s$ or the job $j$ (the waiting jobs have elapsed time $\ell\le s$); the complete jobs with $p>s$ number $m-(u-u^{\le})$, because $u-u^{\le}$ of the $m$ jobs with $p>s$ are unfinished. So
\begin{equation}\label{eq:kbound}
k\le m-u+u^{\le}+1 .
\end{equation}
If $k=0$ the bracket in \eqref{eq:psi} equals $C'_s$. Let $k\ge1$ and $\xi'=k/m$. Since $k(k-1)+Rk(k+1)=(1+R)k^2+(R-1)k$,
\[
k\,m-\tfrac{k(k-1)}2-R\tfrac{k(k+1)}2=m^2h(\xi')-\tfrac{(R-1)k}2\le m^2h(\xi').
\]
Put $H=h(\tilde\xi)$ if $w(\ell)\ge\tilde w$ and $H=h(\xi_\ell)$ with $\xi_\ell=x(w(\ell))\in[0,\tilde\xi)$ if $w(\ell)<\tilde w$. By (a), $w(\ell)\ge w_0$ in either case.

\emph{Case $w(\ell)\ge\tilde w$.} Since $h$ is maximal at $\tilde\xi$, $m^2h(\xi')\le m^2h(\tilde\xi)\le m(m+1)H=2\Phi_s(p)H$.

\emph{Case $w_0\le w(\ell)<\tilde w$.} From $u(u-1)/2\ge T_\ell=(1-\xi_\ell)^2n_\ell(n_\ell+1)/2$ we get $(u-\tfrac12)^2=u(u-1)+\tfrac14\ge(1-\xi_\ell)^2(n_\ell+\tfrac12)^2$, hence $u-1\ge(1-\xi_\ell)\,n_\ell-\xi_\ell/2$. With \eqref{eq:kbound} and $n_\ell=m+d$,
\[
k\le m-(1-\xi_\ell)(m+d)+\tfrac{\xi_\ell}2+u^{\le}\le\xi_\ell\,m+\tfrac{\xi_\ell}2+\xi_\ell\,u^{\le},
\]
where $d\ge u^{\le}$ and $1-\xi_\ell\ge0$ were used. So $\xi'\le\xi_\ell+(\tfrac{\xi_\ell}2+\xi_\ell u^{\le})/m$. If $\xi'\le\xi_\ell$ then $h(\xi')\le h(\xi_\ell)$ because $h$ is increasing on $[0,\tilde\xi]$, and $m^2h(\xi')\le m(m+1)h(\xi_\ell)$. Otherwise $\xi_\ell<\xi'$; by concavity of $h$ and $0\le h'\le1$ on $[0,\tilde\xi]$,
\[
m^2h(\xi')\le m^2h(\xi_\ell)+m\,h'(\xi_\ell)\,\tfrac{\xi_\ell}2+m\,h'(\xi_\ell)\,\xi_\ell u^{\le}\le m(m+1)\,h(\xi_\ell)+m\,\xi_\ell\,u^{\le},
\]
using $h'(\xi)\,\xi\le2h(\xi)$. Since $\xi'>\xi_\ell$ we have $m\xi_\ell<k$, so the last term is at most $k\,u^{\le}$.

Each pair counted in $k\,u^{\le}$ (a crosser $a$ of $s$ after the commit and an unfinished job $b$ with $p_b\le s$) is counted in $C'_s$, since $b$ is unfinished at all earlier times, in particular when $a$ crosses $s$. Therefore in both cases the bracket in the second integral of \eqref{eq:psi} is at most $2\Phi_s(p)\,H+2C'_s$, and by \eqref{eq:cov}
\[
\int_\ell^\infty[\dots]\,ds\le2\,\OPT\,(1-w(\ell))\,H+2\int_\ell^\infty C'_s\,ds .
\]

\emph{(f) Conclusion.} By Lemma~\ref{lem:pairs} applied to the states at $t^*$ and after the commit, $\int_0^\ell C_s\,ds+2\int_\ell^\infty C'_s\,ds\le2\int\eta_s\,ds=2\eta$. Adding (d) and (e),
\[
\frac{\psi(z')}{2\,\OPT}\le\int_0^{w(\ell)}q(x)\,dv+(1-w(\ell))\,H+\beta .
\]
If $w_0\le w(\ell)<\tilde w$, the right side is $\Gamma_x(w(\ell))+\beta=0$ by Proposition~\ref{prop:target}(i). If $w(\ell)\ge\tilde w$, then $q(x(v))=q(1)=-(R-1)/2$ for $v\ge\tilde w$, and writing $1-w(\ell)=(1-\tilde w)-(w(\ell)-\tilde w)$ the right side equals
\[
\int_0^{\tilde w}q(x)+(1-\tilde w)h(\tilde\xi)-(w(\ell)-\tilde w)\bigl(\tfrac{R-1}2+h(\tilde\xi)\bigr)+\beta\le-\beta+\beta=0
\]
by Proposition~\ref{prop:target}(ii). In both cases $\psi(z')\le0$ for every $z'\in[z,p_j]$, which contradicts $\psi'(z+)>0$. Hence $\mathcal T=\emptyset$ and $U_s(U_s-1)/2\le T_s$ for all regular $s$.

Finally $T_s=0$ for $s\ge p_{\max}$, so by \eqref{eq:cov} with $g=(1-x)^2$ and Proposition~\ref{prop:target}(iii),
$S\le\int T_s\,ds=\OPT\int_0^1(1-x)^2=\OPT[(c-1)+2(\Ks-1)\beta]$. \qedhere
\end{proof}

\section{The smoothness bound}\label{sec:upper}

\begin{theorem}\label{thm:upper}
Let $R>2$, $c=c(R)$ and $\Ks=(R-c)/(R-2)$. For every instance with predicted order $1,\dots,n$ and inversion error $\eta$,
\[
\mathrm{cost}(\MRC)\le c\,\OPT+2\Ks\,\eta,
\]
and $\mathrm{cost}(\MRC)\le c\,\OPT+(2\Ks-1)\,\eta$ whenever $\eta\le(R-2)\OPT/2$. The multiple is independent of $n$.
\end{theorem}

\begin{proof}
Let $y=\eta/\OPT$. If $y\le(R-2)/2$ then $w_0=2y/(R-2)\le1$ (for $w_0=1$ the profile is $0$ and $S\le\OPT$ holds trivially, since $U_s(U_s-1)/2\le\Phi_s(p)$). Corollary~\ref{cor:cost} and Theorem~\ref{thm:budget} give
\[
\mathrm{cost}\le\OPT+(c-1)\OPT+2(\Ks-1)\eta+\eta=c\,\OPT+(2\Ks-1)\,\eta .
\]
If $y>(R-2)/2$, then by (F4) $\mathrm{cost}\le R\,\OPT=c\,\OPT+(R-c)\OPT=c\,\OPT+\Ks(R-2)\OPT<c\,\OPT+2\Ks\,\eta$. In both cases $\mathrm{cost}\le c\,\OPT+2\Ks\eta$. \qedhere
\end{proof}

\begin{corollary}
The best multiple is
\[
K^{\mathrm{best}}(R)=\sup_{\text{instances}}\frac{\mathrm{cost}-c\,\OPT}{\eta},
\]
and it satisfies $\Ks\le K^{\mathrm{best}}(R)\le2\Ks$ for every $R>2$. For $R=3$, $1.844\le K^{\mathrm{best}}\le3.69$.
\end{corollary}

The factor $2$ arises because a pair that crosses a layer is paid twice in the proof of Theorem~\ref{thm:budget}: once in $C'_s$ and once in the term $k\,u^{\le}$. A bound with $\eta$ instead of $2\eta$ for these pairs in step (f) would give the multiple $\Ks$.

\section{Numerical checks}\label{sec:numerics}

The algorithm $\MRC$ was simulated in exact rational arithmetic for a predicted order given by the index order. On the family of Theorem~\ref{thm:lower} the simulation agrees with the closed form for $n$ from $20$ to $160$, and the closed form approaches $\Ks$ from below for $n$ up to $10^6$. On random and structured instances (ties, several long jobs, many short jobs, nearly sorted and reversed orders) at $R=2.2$, $3$ and $6$ the bound $\mathrm{cost}\le c\,\OPT+2\Ks\eta$ held in every case. The largest observed values of $(\mathrm{cost}-c\,\OPT)/\eta$ were $1.159$ for $R=2.2$ ($\Ks=3.812$), $1.337$ for $R=3$ ($\Ks=1.844$) and $1.059$ for $R=6$ ($\Ks=1.242$), so they stayed below $\Ks$. These checks are finite and do not prove the theorems; they test the identities of Section~\ref{sec:layer} and the budget inequality of Theorem~\ref{thm:budget} on the instances they cover.

\section{Scope, limits and the open question}\label{sec:open}

\begin{itemize}
\item The results concern the algorithm $\MRC$ of \cite{BP26} with a predicted order, the total completion time, a single machine and preemption. The inversion error is the one of \cite{LM22}.
\item The proof uses the statements (F1) to (F6) from \cite{BP26} as stated there. All layerwise statements are for regular layers; the exceptional layers form a finite set and do not affect the integrals.
\item The best multiple lies in $[\Ks,2\Ks]$. \emph{Open question:} is the best multiple equal to $\Ks$? The lower bound of Theorem~\ref{thm:lower} gives $\Ks$ and the upper bound gives $2\Ks$. The proof loses the factor $2$ because a pair that crosses a layer is charged twice, and the question is whether it can be charged once.
\item The questions of \cite{BP26} on smoothness of other Pareto-optimal algorithms, and on the best smoothness subject to Pareto-optimality, are not addressed here.
\end{itemize}

\section*{Use of AI}

The author chose the problems and is responsible for the content.

\end{document}